\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\allowdisplaybreaks[2]
\title[Kernel regret on temporal feedback graphs]{Minimax kernel regret on arbitrary temporal feedback graphs}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Minimax kernel regret on arbitrary temporal feedback graphs},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
For any temporal feedback graph we characterize online regret against a vector-valued kernel ball by a game on Gram matrices. The payoff subtracts a separate prediction advantage for each visible submatrix. A finite second-order cone program gives two-sided bounds and a playable predictor, with explicit discretization and output-dimension errors. The value stabilizes in dimension at most the number of rounds. For transitive feedback the whole problem reduces to one polynomial-size semidefinite program, with equality as soon as the output dimension reaches the rank of an optimal solution.
\end{abstract}
\maketitle

\section{The value}

Fix visible sets $S_i\subset\{1,\ldots,i-1\}$ for $1\le i\le n$.
Assume transitivity, so $j\in S_i$ implies $S_j\subset S_i$.
This includes arbitrary delivery times with perfect recall. Let
$b_1,\ldots,b_n$ be fixed feature vectors with Gram matrix $K$ and
$\|b_i\|\le1$. Let $a_i>0$ be known. A prediction $x_i$ in the
unit ball of $\R^d$ may depend on $(g_j)_{j\in S_i}$. The gradients
satisfy $\|g_i\|\le a_i$. We minimize worst-case regret
\begin{equation}\label{reg}
 \sum_i\langle g_i,x_i\rangle-
 \min_{\|W\|_{\rm HS}\le1}\sum_i\langle g_i,Wb_i\rangle
 =\sum_i\langle g_i,x_i\rangle+\left\|\sum_i g_i b_i^\top\right\|_F.
\end{equation}
Only the span of the features is needed. Identical unit features give
the ordinary fixed comparator. Features encoding tasks or time give
comparisons to a family of predictions with a shared norm budget.

Write $R_d$ for the minimax value. It is the same with randomized rules
evaluated in expectation against a fixed array of gradients, by replacing
each rule by its mean. A pair is visible if one endpoint observes the
other. Set $D=\diag(a_1,\ldots,a_n)$ and $H=DKD$. Define
\begin{equation}\label{SDP}
 L^2=\max\big\{\tr(HX): X\succeq0,\ X_{ii}=1,\
 X_{ij}=0\ \text{on visible pairs}\big\}.
\end{equation}

\begin{theorem}\label{value}
Let $r$ be the rank of any optimum in \eqref{SDP}. For $d\ge r$,
$R_d=L$. In every dimension,
\[
 (2c_d^2-1)L\le R_d\le L,\qquad
 c_d=\sqrt{2/d}\,\frac{\Gamma((d+1)/2)}{\Gamma(d/2)}.
\]
The lower factor is positive, equals $4/\pi-1$ at $d=1$ and is
$1-1/(2d)+O(d^{-2})$. The upper bound holds pathwise for convex
losses with subgradients of the indicated sizes when the feedback
consists of the chosen subgradients.
\end{theorem}

Gatmiry and Schneider \cite{GS} introduced temporal feedback graphs and
gave constant-factor guarantees for two experts on transitive graphs.
Li and Li \cite[Lemma 10 and Appendix E.1]{LL} use the unit-diagonal orthogonality
program for a lower bound on two-expert regret, and show that direction
matters on general graphs. The all-ones objective of \eqref{SDP} is
precisely their program. The point here is the sharp value for Euclidean
prediction, including arbitrary positive semidefinite objectives, and
a matching algorithm. The latter uses transitivity to reconstruct
the earlier projections required by the dual. The dimension comparison
uses the first Gaussian moment of both a projected gradient and a
projected comparator.

\section{Turning the dual into decisions}

For a symmetric matrix $A$ supported on the diagonal and the visible
pairs, dual feasibility is $A\succeq H$. The minimum of $\tr A$ under
these conditions is $L^2$. This is ordinary semidefinite duality
\cite{VB}, with identity strictly feasible in the primal and a large
scalar matrix strictly feasible in the dual.

\begin{proposition}\label{algorithm}
For every feasible $A$ of positive trace and every $s>0$, there is a
predictor with regret at most $(s+\tr A/s)/2$. A feasible primal matrix
of rank at most $d$ gives the lower bound $\sqrt{\tr(HX)}$.
\end{proposition}

\begin{proof}
For the upper bound use auxiliary gradients $h_i$ of norm at most one.
In order, form
\[
 y_i=-\frac{1}{s a_i}\sum_{j\in S_i}A_{ij}h_j,\qquad
 x_i=\frac{y_i}{\max(1,\|y_i\|)} .
\]
Write $f_i=g_i/a_i$. If $\|y_i\|>1$ set
$h_i=f_i-\min(0,\langle f_i,x_i\rangle)x_i$.
Otherwise set $h_i=f_i$. For any $\|u\|\le1$,
\[
 \|h_i\|\le1,\qquad
 \langle f_i,x_i-u\rangle\le\langle h_i,y_i-u\rangle.
\]
Indeed in the exterior case a nonnegative radial component gains by
moving from $x_i$ to $y_i$, and a negative radial component contributes
a nonpositive term at $x_i$ that we remove. This projection device is
related to constrained reductions in \cite{CO}. To compute $h_j$ for
$j\in S_i$ one may replay the construction on $S_i$ in order. All
needed predecessors belong to $S_i$.

Apply the displayed inequality at $u=Wb_i$, multiply by $a_i$, sum
and maximize over $W$. With $B_{ij}=\langle h_i,h_j\rangle$ this gives
\[
 \begin{aligned}
 \operatorname{Reg}
 &\le -\frac{1}{s}\sum_i\sum_{j\in S_i}A_{ij} B_{ij}
                   +\sqrt{\tr(HB)}\\
 &\le -\frac{1}{s}\sum_i\sum_{j\in S_i}A_{ij} B_{ij}
                   +\frac{s}{2}+\frac{\tr(AB)}{2s}
 \le \frac{s}{2}+\frac{\tr A}{2s}.
 \end{aligned}
\]
Every off-diagonal term cancels. This argument also bounds the
linearized regret of a convex loss at the realized decision.

For the converse write $X_{ij}=\langle u_i,u_j\rangle$ using unit
vectors in $\R^d$. Draw one Haar orthogonal matrix $U$ and put
$g_i=a_i Uu_i$. Reflection through $u_i^\perp$ on the right of $U$
fixes all visible vectors while changing the sign of $g_i$. Thus
each prediction has expected loss zero. The comparator norm is
$\sqrt{\tr(HX)}$ on every draw.
\end{proof}

Taking $s=\sqrt{\tr A}$ proves the equality assertion of Theorem~\ref{value}.
When $L=0$ the diagonal objective at $X=I$ shows that every feature is
zero, and the zero rule suffices. For example with no feedback and
orthogonal unit features the sharp regret is $\sqrt{\sum_i a_i^2}$
in every dimension, by a rank-one optimum. With a single common unit
feature and consecutive batches, each seeing precisely the earlier
batches, it is
\[
 \left[\sum_{\rm batches\ B}\left(\sum_{i\in B} a_i\right)^2\right]^{1/2}
\]
in dimension at least the batch count. Assign one orthogonal vector
per batch and use $|X_{ij}|\le1$ for the reverse bound.

\section{Dimension reduction}

\begin{proof}[Proof of the dimension comparison in Theorem~\ref{value}]
Take an optimal unit vector representation $u_i\in\R^r$ and put
$M=\sum_i a_i u_i b_i^\top$, so $\|M\|_F=L>0$. Let $P$ be a
$d\times r$ matrix of independent $N(0,1/d)$ entries \cite[Sec.~2]{BOV}. Use
\[
 v_i=Pu_i/\|Pu_i\|,\quad g_i=a_i v_i,\quad
 Z=L^{-1}\sum_i a_i v_i b_i^\top,\quad Y=PM/L.
\]
A projected vector $Pu_i$ is independent of the entire visible list,
by joint normality and orthogonality. The prediction losses again have
mean zero. Moreover the expected Gram matrix of the $v_i$ is feasible
in \eqref{SDP}, giving $\E\|Z\|_F^2\le1$. We have
$\E\|Y\|_F^2=1$ and
\[
 \E\langle Z,Y\rangle_F=c_d
\]
since $\E[Pu_j\mid Pu_i]=\langle u_j,u_i\rangle Pu_i$ and
$\E\|Pu_i\|=c_d$. The latter integral is the chi mean divided by
$\sqrt d$. Diagonalizing $MM^\top/L^2$ gives
$\|Y\|_F^2$ as a convex combination of squared normalized chi variables.
Concavity of the square root therefore gives
$\rho=\E\|Y\|_F\ge c_d$.

In the Hilbert space of square-integrable matrices take
$Q=Y/\|Y\|_F$. Decompose both $Z$ and $Q$ along the unit vector $Y$
and its orthogonal complement. Cauchy--Schwarz yields
\[
 \E\|Z\|_F\ \ge\ \E\langle Z,Q\rangle_F
 \ge c_d\rho-\sqrt{(1-c_d^2)(1-\rho^2)}
 \ge 2c_d^2-1 .
\]
This is the desired lower bound. Concavity also gives $c_d\ge c_1$
by averaging the squares of scalar Gaussians. Stirling's formula
gives the expansion.
\end{proof}

\section{Computable bounds}

\begin{corollary}\label{repair}
Suppose $X$ satisfies the affine primal constraints and $A$ has dual
support. Put $u=\max(0,-\lambda_{\min}(X))$ and
$v=\max(0,-\lambda_{\min}(A-H))$. Then
\[
 \frac{\tr(HX)+u\tr H}{1+u}\le L^2\le\tr A+nv.
\]
The right side gives the squared guarantee of a playable predictor.
\end{corollary}
\begin{proof}
Use $(X+uI)/(1+u)$ and $A+vI$ in the two programs.
\end{proof}

The companion code follows the logarithmic barrier in the free primal
entries. At a central point $H+\mu X^{-1}$ has dual support and
duality gap $n\mu$. For approximate points it deletes the forbidden
entries and applies Corollary~\ref{repair}. The returned numbers use
floating-point eigenvalues. Rigorous enclosures can use any certified
upper bounds on $u,v$. The schedule and kernel enter once, before
predictions begin.

\section{Arbitrary temporal feedback}

We now drop transitivity. In particular a learner who sees $g_j$ need not see the information used to predict at $j$. The replay proof of Proposition~\ref{algorithm} then fails. Retain the information rule in \eqref{reg}, so decisions may use only the specified observations. In fact the following formulation applies to arbitrary sets $S_i$ avoiding $i$ whenever predictions are functions of the listed data alone.

Let $\mathcal G_d=\{X\succeq0:\ X_{ii}\le1,\ \rank X\le d\}$. For a finite law $\pi$ on this set, write $U_i=X_{S_i S_i}$ and $m_i(U_i)=\E_\pi[X_{S_i i}\mid U_i]$. Use the Moore--Penrose inverse and interpret an empty term as zero. Put $A_*=\sum_i a_i$.

\begin{theorem}\label{arbitrary}
For every $d\ge1$,
\begin{equation}\label{gramgame}
 R_d=\sup_\pi\left\{\E_\pi\sqrt{\tr(HX)}-
 \sum_i a_i\,\E_\pi\sqrt{m_i(U_i)^t U_i^\dagger m_i(U_i)}\right\}.
\end{equation}
In particular $R_d=R_n$ when $d\ge n$. In smaller dimensions
\[
 c_d R_n-2A_*\sqrt{2(1-c_d)}\le R_d\le R_n .
\]
\end{theorem}
\begin{proof}
For the lower bound draw $X$ and choose a realization by columns $f_i=g_i/a_i$ in $\R^d$, rotating all columns by one independent Haar orthogonal matrix. Given $X$, the visible list $F_{S_i}$ has distribution depending only on $U_i$. Conditional on this list and $X$, the mean of $f_i$ is its projection onto the visible span, because reflection fixes that span and negates its orthogonal complement. Projection gives $F_{S_i}U_i^\dagger X_{S_i i}$. Averaging over $X$ therefore replaces the last column segment by $m_i(U_i)$. The best expected prediction loss is minus $a_i$ times the norm of this conditional mean. This proves the lower bound.

For the upper bound first restrict each normalized gradient to a finite $\epsilon$-net of the unit ball. The finite-history minimax theorem gives the value as the maximum over laws on arrays of
\[
 \E\left\|\sum_i a_i f_i b_i^t\right\|_F-
 \sum_i a_i\,\E\|\E[f_i\mid F_{S_i}]\|.
\]
Indeed one can randomize over the finite arrays and minimize separately on each visible history, using compact convex balls for predictions. Rotating the array by a common random rotation preserves the first term and can only reduce the prediction advantages. To see this, revealing the rotation as well would give the original advantages, and conditional Jensen applies when it is hidden. The rotated value is the expression in \eqref{gramgame} for the law of the Gram matrix. On arbitrary inputs round each visible vector separately to the net and use the minimizing rule. Both the prediction and comparator terms change by at most $\epsilon A_*$ each. Let $\epsilon\downarrow0$.

For the dimension bound take any rotated law in dimension $n$ and an independent Gaussian projection $P$ as in the proof of Theorem~\ref{value}. Use gradients proportional to $\widetilde f_i=\|f_i\|P f_i/\|P f_i\|$, zero at $f_i=0$. Their mean distance to $P f_i$ is bounded by $\sqrt{2(1-c_d)}$, by the second moment of the normalized chi deviation. The projected comparator has expected norm at least $c_d$ times the previous one by the same chi argument as above. Revealing $P$ and the original visible vectors to the learner, the conditional means of $P f_i$ are $P\E[f_i\mid F_{S_i}]$, whose expected norms equal $c_d$ times the original advantages before weighting. Replacing the projected columns by $\widetilde f_i$ changes each total by at most $A_*\sqrt{2(1-c_d)}$. The learner with less information can do no better. The upper bound follows by inclusion of the Gram sets.
\end{proof}

The formula isolates the role of direction. The conditional expectation groups matrices by the entire observed submatrix at each decision. Li and Li \cite{LL} use simulation of a hidden comparator for expert advice. Here the observed second moments permit a direct finite game for kernel comparators, with an explicit extension of its strategies off the grid.

\begin{theorem}\label{gramgrid}
Let $0<\eta<1$ and $h=\eta/(2n)$. Form the finite set of symmetric matrices $Y$ with entries in $h\mathbb Z$, diagonal at most one and $Y\succeq(\eta/2)I$. Let $V$ be the maximum of the expression in \eqref{gramgame} over laws on this set. Then
\[
 V\le R_n\le\frac{V+\sqrt{2\eta}\, A_*}{\sqrt{1-\eta}} .
\]
One second-order cone program with at most $(1+4n/\eta)^{n(n+1)/2}$ matrix scenarios yields both $V$ and a predictor attaining the upper bound in every dimension.
\end{theorem}
\begin{proof}
For each visible grid block $B=Y_{S_i S_i}$ choose one coefficient vector $z_i(B)$ with $z_i(B)^t B z_i(B)\le1$. Minimize the maximum over grid scenarios of
\[
 \sqrt{\tr(HY)}+\sum_i a_i z_i(B)^t Y_{S_i i}.
\]
This is a finite conic program. Exchanging the finite scenario mixture with the compact coefficient sets and minimizing over each vector yields $V$.

For any true Gram matrix $X$, round $(1-\eta)X+(3\eta/4)I$ entrywise to the nearest grid point with common tie convention. The operator error is at most $nh/2=\eta/4$, so $Y=(1-\eta)X+E$ with $(\eta/2)I\preceq E\preceq\eta I$. In particular $Y$ lies in the finite set. Each visible grid block can be computed locally. Play $x_i=\sqrt{1-\eta}\,F_{S_i}z_i(B)$, feasible by the lower matrix bound. After multiplying regret by $\sqrt{1-\eta}$ the comparator term is at most $\sqrt{\tr(HY)}$. The prediction terms differ from the grid terms by at most $\sum_i a_i\|z_i(B)\|\eta\le A_*\sqrt{2\eta}$. This proves the upper bound. The lower follows by Theorem~\ref{arbitrary}. Counting grid entries gives the stated size.
\end{proof}

\end{document}